\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!60!black]{hyperref}
\hypersetup{pdftitle={Sharp order thresholds for Drury's permanent conjecture},
            pdfauthor={Yair Lavi}}
\newcommand{\supplementdoi}{10.5281/zenodo.25815396}
\usepackage{microtype}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ran}{ran}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\DeclarePairedDelimiterX{\ip}[2]{\langle}{\rangle}{#1,#2}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{Sharp order thresholds for Drury's permanent conjecture}
\author{Yair Lavi}
\date{31 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $A=(a_{ij})$ be an $n\times n$ Hermitian positive semidefinite
matrix. Drury's permanent conjecture asserts that, for every index $r$,
\[
 \per(A)^2\ge (a_{rr}\per(A[-r]))^2+
 \left(\sum_{j\ne r}|a_{rj}|^2\per(A[-r,-j])\right)^2,
\]
where the indicated rows and columns are deleted to form each principal
submatrix. We prove that this inequality holds for every such matrix and
every index if and only if $n\le3$. For real positive semidefinite
matrices, we prove that the inequality holds universally if and only if
$n\le7$. We characterize
equality in both ranges. The proof at real order seven is
computer-assisted: it reduces the inequality to a comparison of two
$6\times6$ matrices, established by an explicit sum-of-squares identity
with integer data verified in exact arithmetic. Counterexamples of
Hutchinson at complex order four and Chalmers at real order eight
establish sharpness.
\end{abstract}


\section{The inequality and the classification}

For a square matrix $A=(a_{ij})_{i,j=1}^n$, its permanent is
\[
 \per(A)=\sum_{\sigma\in S_n}\prod_{i=1}^n a_{i,\sigma(i)},
\]
where $S_n$ is the set of permutations of $\{1,\ldots,n\}$.
We set the permanent of the empty matrix equal to one. For a set $J$ of
indices, $A[-J]$ is the principal submatrix obtained by deleting all rows
and columns in $J$; we abbreviate $A[-\{r\}]$ as $A[-r]$ and
$A[-\{r,j\}]$ as $A[-r,-j]$.
The symbol $A^*$ denotes conjugate transpose. A matrix is Hermitian
if $A=A^*$. A matrix is positive
semidefinite, written $A\succeq0$, if $A=A^*$ and $u^*Au\ge0$ for every
column vector $u$. For real matrices this means symmetry and
$u^TAu\ge0$. We write $A\succ0$ when $A=A^*$ and $u^*Au>0$ for
every nonzero vector $u$, and $A\preceq B$ when $B-A\succeq0$.

Fix a distinguished index $r$ and define
\begin{equation}\label{eq:quantities}
 x=a_{rr}\per(A[-r]),\qquad
 q=\sum_{j\ne r}|a_{rj}|^2\per(A[-r,-j]),\qquad W=\per(A)-x.
\end{equation}
Drury's quadratic inequality is
\begin{equation}\label{eq:main}
                         \per(A)^2\ge x^2+q^2.
\end{equation}
These quantities are real when $A\succeq0$. Their nonnegativity where
needed below follows from the polynomial representation in
Lemma~\ref{lem:gram} and the real border expansion in
Lemma~\ref{lem:border}.

F. Zhang recorded \eqref{eq:main} in 2016 as equation (20) of his survey
\cite{Zhang}, attributing it to a private communication from Drury dated
30 May 2016. Hutchinson \cite{Hutchinson} disproved it with a complex
matrix of order four. Chalmers \cite[Theorem 2.1]{Chalmers} gave a real
counterexample of order eight and explicitly left open the least possible
order of a real counterexample \cite[Section 4]{Chalmers}. We prove
validity for every Hermitian positive semidefinite matrix of order at most
three and every real positive semidefinite matrix of order at most seven,
and characterize equality in both ranges. Together with these
counterexamples, our results establish that the least counterexample
orders are four over the complex numbers and eight over the reals.

Appending an identity block to either counterexample produces a positive
semidefinite matrix of any larger order. If the distinguished index remains
in the original block, the permanent and the quantities $x$ and $q$ are
unchanged: the identity block has permanent one, and all new entries in the
distinguished row are zero. Thus \eqref{eq:main} fails in every complex order
$n\ge4$ and every real order $n\ge8$.

Inequality \eqref{eq:main} is known as the Drury permanent conjecture.
Its significance comes partly from its connection to Chollet's
conjecture \cite{Chollet}, which asserts
\[
                    \per(A\circ B)\le\per(A)\,\per(B)
\]
for positive semidefinite matrices $A,B$ of the same order, where
$\circ$ denotes the entrywise product. As F. Zhang \cite[Section 7]{Zhang}
observes, validity of Drury's inequality in all orders would imply
Chollet's conjecture.

Chollet's inequality was proved for orders at most three by Gregorac
and Hentzel \cite{GregoracHentzel}, and for order four by Rodtes
\cite{Rodtes}, following Hutchinson's proof for real matrices of order
four \cite{HutchinsonChollet}. Z.~Liu \cite{LiuChollet} and T. Zhang
\cite{TZhang} have recently announced proofs in all orders. Corollary~\ref{cor:chollet} gives an
independent proof for real matrices of order at most seven as a consequence
of our quantitative form of Drury's inequality.

The deletion convention matters: each submatrix in the sum defining $q$
has order $n-2$. It retains the original indices of $A$. Thus, if $r=1$
and $B=A[-1]$ is renumbered from $1$ to $n-1$, the summand indexed by
$j$ uses the deletion of position $j-1$ from $B$, as in
\cite{Hutchinson}.

The inequality $q\le \per(A)$, equation (21) of
\cite{Zhang}, follows from \eqref{eq:main}. Recent counterexamples
to that assertion \cite{Liqsweep,Lavi} do not determine the first failure of
\eqref{eq:main}; in fact, the matrices of Hutchinson and Chalmers verified
in Section~\ref{sec:endpoints} satisfy
$q\le \per(A)$ at every distinguished index. 

\begin{theorem}[Order classification]\label{thm:classification}
Let $n\ge1$. Inequality \eqref{eq:main} holds for every Hermitian
positive semidefinite matrix of order $n$ and every distinguished index
if and only if $n\le3$. It holds for every real positive semidefinite
matrix of order $n$ and every distinguished index if and only if
$n\le7$.
\end{theorem}

\begin{theorem}[Quantitative real bound]\label{thm:quantitative}
For every real positive semidefinite matrix $A$ of order $1\le n\le7$
and every distinguished index, the quantities in \eqref{eq:quantities}
satisfy
\begin{equation}\label{eq:quantitative}
 q^2\le\frac{197}{100}xW,\qquad
 \per(A)^2-x^2-q^2\ge W^2+\frac3{100}xW\ge0.
\end{equation}
Equality in \eqref{eq:main} holds exactly when some diagonal entry of
$A$ is zero or every off-diagonal entry in the distinguished row is zero.
\end{theorem}

The real proof rests on the quantitative estimate
$q^2\le(197/100)xW$. Since $x,W\ge0$, the identity
$\per(A)^2-x^2-q^2=W^2+2xW-q^2$ shows that any coefficient at most $2$
suffices. We establish this estimate through a comparison of two
matrices constructed from a six-vector Gram matrix.

The comparison is proved by expressing its quadratic form as a sum of
squared norms of trace-free tensors. The construction uses tensors with
one, three and five slots, organized by slot symmetries and permutations
of the six vector labels. Candidate Gram matrices were found by
floating-point semidefinite optimization, then rounded and adjusted by
solving the coefficient equations exactly.

The proof is computer-assisted. Its approximately 1.6 MB certificate
contains fifteen positive definite Gram blocks with 468 rows. A
standalone verifier checks positive definiteness, the required tensor
identities, and all 390,336 polynomial coefficients using exact arithmetic.

Section~\ref{sec:reduction} gives the reduction by a two-column
compression. Sections~\ref{sec:projection}--\ref{sec:certificate}
define the tensors and prove the certificate identity.
Section~\ref{sec:complex} proves the complex assertion through order
three. Section~\ref{sec:endpoints} verifies the counterexamples of
Hutchinson and Chalmers and completes the classification.
Section~\ref{sec:scope} discusses the scope of the result and bounds on
the real constant. Appendix~\ref{app:reproduction} describes certificate
reproduction and independent checks. Appendix~\ref{app:kernel} determines
the kernel of the cofactor comparison.

\section{From the cofactor comparison to the real inequality}
\label{sec:reduction}

We use a polynomial inner product to control signs, including at singular
matrices. For a multiindex $\alpha=(\alpha_1,\ldots,\alpha_d)$ of
nonnegative integers, put $X^\alpha=\prod_a X_a^{\alpha_a}$ and
$\alpha!=\prod_a\alpha_a!$. Give complex polynomials the inner product
\[
 \ip*{\sum_\alpha f_\alpha X^\alpha}{\sum_\alpha g_\alpha X^\alpha}
       =\sum_\alpha\alpha!\,\overline{f_\alpha}g_\alpha.
\]
Thus distinct monomials are orthogonal. For $v\in\C^d$, let
$\ell_v(X)=\sum_a v_aX_a$, and on vectors use
$\ip v w=\sum_a\overline{v_a}w_a$.

The following identity is a polynomial form of the classical
symmetric-tensor interpretation of permanents \cite{MarcusNewman}.

\begin{lemma}[Polynomial Gram identity]\label{lem:gram}
If $v_1,\ldots,v_m,w_1,\ldots,w_m\in\C^d$, then
\begin{equation}\label{eq:gram}
 \ip*{\prod_{i=1}^m\ell_{v_i}}{\prod_{j=1}^m\ell_{w_j}}
       =\per\bigl((\ip{v_i}{w_j})_{i,j=1}^m\bigr).
\end{equation}
In particular, a positive semidefinite matrix has nonnegative permanent,
and its permanent is positive if all its diagonal entries are positive.
\end{lemma}
\begin{proof}
Expand each product by assigning a coordinate to each factor. Two
assignments with the same multiplicities $\alpha$ can be matched by
exactly $\alpha!$ permutations. Thus
\begin{align*}
 \ip*{\prod_{i=1}^m\ell_{v_i}}{\prod_{j=1}^m\ell_{w_j}}
 &=\sum_{\sigma\in S_m}\sum_{a_1,\ldots,a_m=1}^d
     \prod_{i=1}^m\overline{(v_i)_{a_i}}(w_{\sigma(i)})_{a_i}\\
 &=\sum_{\sigma\in S_m}\prod_{i=1}^m\ip{v_i}{w_{\sigma(i)}}
  =\per\bigl((\ip{v_i}{w_j})_{i,j=1}^m\bigr).
\end{align*}

Every positive semidefinite matrix has a Gram representation
$a_{ij}=\ip{v_i}{v_j}$, obtained, for example, from its spectral
decomposition. Its permanent is consequently
$\norm*{\prod_i\ell_{v_i}}^2$. If all diagonal entries are positive,
each $v_i$ and hence each linear form is nonzero. A product of nonzero
polynomials is nonzero, so this squared norm is strictly positive.
The empty product has norm one, covering $m=0$.
\end{proof}

For a real positive semidefinite matrix $B$ of order $m$, define
\begin{equation}\label{eq:cofactors}
 C_{ij}=\per(B(j\mid i)),\qquad
 D=\diag(C_{11},\ldots,C_{mm}),
\end{equation}
where $B(j\mid i)$ deletes row $j$ and column $i$.
Transposition shows that $C$ is symmetric. The proof of
Theorem~\ref{thm:quantitative} rests on the following comparison.
\begin{theorem}[Six-vector comparison]\label{thm:comparison}
For every real positive semidefinite $6\times6$ matrix $B$,
\begin{equation}\label{eq:comparison}
                         100DBD\preceq197\,\per(B)C.
\end{equation}
\end{theorem}
No nonsingularity or diagonal normalization is required.
Appendix~\ref{app:kernel} determines the kernel of the comparison matrix
$197\,\per(B)C-100DBD$.
We prove this theorem in Section~\ref{sec:certificate}. We now establish
its implication for the original inequality; all arguments in this
section are independent of the particular certificate construction.

\begin{lemma}[Border expansion]\label{lem:border}
Let
\[
 A=\begin{pmatrix}B&z\\z^T&t\end{pmatrix}\succeq0
\]
be real, with its last index distinguished, and define $C,D$ as in
\eqref{eq:cofactors}. Then
\begin{equation}\label{eq:border}
             x=t\per(B),\qquad W=z^TCz,\qquad q=z^TDz,
\end{equation}
and $\per(B)\ge0$, $C\succeq0$, $D\succeq0$.
\end{lemma}
\begin{proof}
Choose real Gram vectors $v_i$ for $B$ and put
$f_i=\prod_{a\ne i}\ell_{v_a}$. Equation \eqref{eq:gram} identifies
$C_{ij}$ with $\ip{f_j}{f_i}$, which equals $\ip{f_i}{f_j}$ over
the reals. Thus $C$ is a Gram matrix and is positive semidefinite;
its diagonal entries are nonnegative. The same lemma gives $\per(B)\ge0$.

In a term of $\per(A)$, either the distinguished index is fixed, giving
$t\per(B)$, or it maps to some $i$ and has preimage $j$ in $B$. The latter
term contains $z_i z_j$, and the remaining bijections sum to
$\per(B(j\mid i))$. Summing over $i,j$ gives
$\per(A)=t\per(B)+z^TCz$. The definition of $q$ gives $q=z^TDz$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quantitative} from Theorem~\ref{thm:comparison}]
First let $n=7$ and permute the distinguished index to the last
position. Compression of $A$ to the two columns $(Dz,0)$ and $(0,1)$
gives
\[
 \begin{pmatrix}z^TDBDz&q\\q&t\end{pmatrix}\succeq0.
\]
Its determinant is nonnegative, so \eqref{eq:comparison} yields
\[
 q^2\le t\,z^TDBDz\le\frac{197}{100}t\per(B)\,z^TCz
                         =\frac{197}{100}xW.
\]
Here $t,x,W\ge0$. Since $\per(A)=x+W$,
\[
 \per(A)^2-x^2-q^2=W^2+2xW-q^2
       \ge W^2+\frac3{100}xW\ge0.
\]
If a diagonal entry of $A$ is zero, each $2\times2$ principal minor
involving that index shows that its entire row and column are zero.
Then $\per(A)=x=q=0$: for $q$, either the zero row remains in the deleted
submatrix or the accompanying entry $a_{rj}$ is zero.
Otherwise Lemma~\ref{lem:gram} gives $t,\per(B),D_{ii}>0$. If $z\ne0$,
then $q>0$, whence the first inequality forces $W>0$ and the second
gives a strict gap. If $z=0$, then $W=q=0$ and equality holds.

For $n<7$, replace $A$ by $A\oplus I_{7-n}$, retaining the
distinguished index; $\oplus$ denotes a block diagonal direct sum and
$I_m$ the identity matrix of order $m$. A nonzero permanent term of a
block diagonal matrix preserves its blocks. Thus the permanent is
multiplicative on direct sums. The four quantities $\per(A),x,q,W$ are
unchanged, because all new entries in the distinguished row are zero.
Both stated equality conditions are also unchanged. This proves the
theorem at every smaller positive order.
\end{proof}

\begin{corollary}[Chollet's inequality through real order seven]
\label{cor:chollet}
For real positive semidefinite matrices $A,A'$ of the same order
$1\le n\le7$,
\[
                       \per(A\circ A')\le\per(A)\,\per(A').
\]
\end{corollary}
\begin{proof}
Cauchy--Schwarz applied to the sums over $S_n$ gives
\[
 \per(A\circ A')^2\le\per(A\circ A)\per(A'\circ A').
\]
It suffices to prove $\per(A\circ A)\le\per(A)^2$. We use induction
on $n$, with orders zero and one immediate. Write $A$ with border $z$,
corner $t$ and leading block $B$ as in Lemma~\ref{lem:border}, put
$w=z\circ z$, and let $\widehat C$ be the cofactor matrix of
$B\circ B$. By the Schur product theorem, $A\circ A\succeq0$.
Lemma~\ref{lem:border} therefore gives $\widehat C\succeq0$ and
\begin{align*}
 \per(A\circ A)
 &=t^2\per(B\circ B)+w^T\widehat Cw\\
 &\le t^2\per(B\circ B)
       +\left(\sum_i z_i^2\sqrt{\widehat C_{ii}}\right)^2.
\end{align*}
Here $|\widehat C_{ij}|\le\sqrt{\widehat C_{ii}\widehat C_{jj}}$
follows from positive semidefiniteness. The induction hypotheses at
orders $n-1$ and $n-2$ give
$\per(B\circ B)\le \per(B)^2$ and $\widehat C_{ii}\le D_{ii}^2$.
The last display is at most $t^2\per(B)^2+(\sum_i z_i^2D_{ii})^2
=x^2+q^2\le \per(A)^2$, by Theorem~\ref{thm:quantitative}.
Finally, $A\circ A'\succeq0$ by the Schur product theorem, so its
permanent is nonnegative by Lemma~\ref{lem:gram}; taking square roots
proves the stated two-matrix inequality.
\end{proof}

\section{Positive pairings on tensors with zero traces}
\label{sec:projection}

The certificate will use tensors in a fixed Euclidean space
$V=\R^6$, even when the Gram vectors span fewer than six dimensions.
For $k=1,3,5$, the tensor power $V^{\otimes k}$ is the real vector
space of arrays $(X_{i_1,\ldots,i_k})$ with each $i_a\in\{1,\ldots,6\}$.
The pure tensor $u_1\otimes\cdots\otimes u_k$ has entries
$\prod_a(u_a)_{i_a}$. Equip this space with the Euclidean coordinate
inner product, so that
\[
 \ip{u_1\otimes\cdots\otimes u_k}{v_1\otimes\cdots\otimes v_k}
                   =\prod_{a=1}^k\ip{u_a}{v_a}.
\]
A slot means one position in this tensor product. For an unordered
pair $a$ of distinct slots, let $S_a$ exchange them. Let
$\tau_a:V^{\otimes k}\to V^{\otimes(k-2)}$ contract those two
slots by their inner product, retaining the order of the remaining
slots. Its adjoint $\tau_a^*$ inserts
$\sum_{j=1}^6 e_j\otimes e_j$ into the chosen positions, where
$e_1,\ldots,e_6$ is the standard orthonormal basis. Define
\begin{equation}\label{eq:operators}
 J_k=\sum_a S_a,\qquad T_k=\sum_a\tau_a^*\tau_a,
 \qquad L_k=J_k-T_k.
\end{equation}
For $k=1$ these are zero. The identity operator is denoted by $I$,
with its space determined by context.
Both $J_k$ and $T_k$ are
self-adjoint and invariant under conjugation by slot permutations.
Since $T_k$ commutes with every slot permutation and $J_k$ is a sum of
such permutations, $J_k$ and $T_k$ commute. Moreover,
$\ip X{T_kX}=\sum_a\norm{\tau_aX}^2$, so $T_k\succeq0$ and
its kernel consists exactly of tensors whose pair traces all vanish.
Let $H_k$ be the orthogonal projection onto that kernel: it acts as
the identity on the kernel and as zero on its orthogonal complement.

\begin{lemma}[Contraction identity]\label{lem:contraction}
For $k=3,5$ and every slot pair $a$,
\begin{equation}\label{eq:contraction}
                     \tau_aL_k=(L_{k-2}-5I)\tau_a.
\end{equation}
\end{lemma}
\begin{proof}
By reordering slots, take $a$ to be the last pair. Pairs avoiding
it contribute $L_{k-2}\tau_a$. The exchange of the last two slots
contributes $\tau_a$, whereas their contraction followed by metric
insertion contributes $-6\tau_a$.
The remaining terms cancel in pairs. If an earlier slot contains
$u$ and the last slots contain $v,w$, exchanging $u,v$ and then
tracing the last pair gives $\ip u w\,v$ in the earlier slot.
Contracting $u,w$, inserting the metric in their positions, and then
tracing the last pair gives the same result with a minus sign.
Exchanging $v,w$ gives the other cancellation. This proves the
identity on pure tensors and hence by linearity on the whole space.
\end{proof}

Let $E_{k,c}=\{X:J_kX=cX\}$. We use $c=0$ for $k=1$,
$c\in\{-3,0,3\}$ for $k=3$, and $c\in\{2,5,10\}$ for $k=5$.
These are the only spaces needed by the certificate, not an assertion
that this list exhausts the spectrum of $J_5$.

\begin{lemma}[Trace projection]\label{lem:projection}
For $k=3,5$ and the stated values of $c$, put
$R_{k,c}=(5+c)I-L_{k-2}$. This operator is positive definite and,
for $X\in E_{k,c}$,
\begin{equation}\label{eq:projection}
 H_kX=X-\sum_a\tau_a^*R_{k,c}^{-1}\tau_aX.
\end{equation}
\end{lemma}
\begin{proof}
For $k=3$, $R_{3,c}=(5+c)I\succ0$. For $k=5$, each slot
exchange is bounded above by $I$, so $J_3\preceq3I$ and
$R_{5,c}\succeq(c+2)I\succ0$. By
\eqref{eq:contraction}, $\tau_aT_kX=R_{k,c}\tau_aX$ on
$E_{k,c}$. Denote the right-hand operator in \eqref{eq:projection}
by $F$. It is the identity on $\ker T_k\cap E_{k,c}$ and satisfies
\[
 FT_kX=T_kX-\sum_a\tau_a^*R_{k,c}^{-1}\tau_aT_kX
       =T_kX-\sum_a\tau_a^*\tau_aX=0.
\]
Since $T_k$ preserves $E_{k,c}$ and is self-adjoint, this space is
the orthogonal direct sum of $E_{k,c}\cap\ker T_k$ and $T_k(E_{k,c})$.
The latter is orthogonal to $\ker T_k$, so $H_k$ vanishes on it.
Thus $F$ and $H_k$ agree on both summands, and $F=H_k$ on $E_{k,c}$.
\end{proof}

For $X,Y\in E_{k,c}$ define the positive pairing
$\beta_{k,c}(X,Y)=\ip{H_kX}{H_kY}$. For one slot it is the ordinary
inner product. For three slots, \eqref{eq:projection} gives
\begin{equation}\label{eq:beta3}
 \beta_{3,c}(X,Y)=\ip X Y-\frac1{5+c}\sum_a\ip{\tau_aX}{\tau_aY}.
\end{equation}
We next make the five-slot formula explicit, so that the certificate
can be checked using only ordinary tensor inner products.

On three slots, let $\Pi_3$ and $\Pi_{-3}$ be the averages of the
six slot permutations with weights $1$ and permutation sign,
respectively. These are the orthogonal projections onto symmetric
and alternating tensors. Put $\Pi_0=I-\Pi_3-\Pi_{-3}$.
Expanding the six permutations shows
$J_3=3(\Pi_3-\Pi_{-3})$. Also, multiplying
\eqref{eq:contraction} for $k=3$ by $\tau_a^*$ and summing gives
\begin{equation}\label{eq:trace-quadratic}
                         T_3^2=(5I+J_3)T_3.
\end{equation}
It follows that
\begin{equation}\label{eq:inverse}
 R_{5,c}^{-1}=
 \left(\sum_{j\in\{3,0,-3\}}\frac{\Pi_j}{5+c-j}\right)
                      \left(I-\frac{T_3}{10+c}\right).
\end{equation}
Indeed, put $A_c=(5+c)I-J_3$. The first factor is $A_c^{-1}$,
all factors commute, and
$(A_c+T_3)(I-T_3/(10+c))=A_c$ by
\eqref{eq:trace-quadratic}. Every denominator is positive.

For $U_{aj}=\Pi_j\tau_aX$ and $V_{aj}=\Pi_j\tau_aY$, substitution
into \eqref{eq:projection} now gives
\begin{equation}\label{eq:beta5}
\begin{split}
 \beta_{5,c}(X,Y)=\ip X Y-
 \sum_{a,j}\frac1{5+c-j}
 \left(\ip{U_{aj}}{V_{aj}}-
       \frac1{10+c}\sum_d\ip{\tau_dU_{aj}}{\tau_dV_{aj}}\right).
\end{split}
\end{equation}
There are ten choices of $a$ in five slots and three choices of $d$
in three slots; $j$ ranges over $3,0,-3$. These formulas apply to
arbitrary tensors in the specified eigenspaces, not only to fully
symmetric tensors. Positivity comes from the projection interpretation,
despite the subtractions in the formulas.

\section{The integer certificate}
\label{sec:certificate}

We now describe every ingredient in a finite identity proving
Theorem~\ref{thm:comparison}. Its integer data are supplied in the
supplement as \texttt{certificate.json}; this file is part
of the proof. Appendix~\ref{app:reproduction} gives the archive location
and reproduction commands. The supplement also contains short exact verification
programs. No numerical optimizer or discovery computation is needed
to check the identity.

\subsection{Words, subsets and tensor rows}

Relabel the six indices by $\mathcal I=\{0,1,\ldots,5\}$. Take
real vectors $v_i\in\R^6$ with $B_{ij}=\ip{v_i}{v_j}$, and let
$y=(y_0,\ldots,y_5)^T\in\R^6$ be arbitrary. A word is an ordered
list $w=(w_1,\ldots,w_{11})$ containing one copy of label $0$ and
two copies of each other label. For $k=1,3,5$, its first $k$
positions specify free tensor slots, and its remaining positions
specify consecutive scalar pairs. The top-level field \texttt{words} contains lists of 19, 78 and 375
words under the string keys \texttt{"1"}, \texttt{"3"} and
\texttt{"5"}, respectively, corresponding to the number of free slots.

For subsets $M,N\subseteq\mathcal I$ of the same size $b$, set
\begin{equation}\label{eq:word}
\begin{split}
 U_{w,M}(N)={}&
 \sum_{\substack{\pi\in S_6\\\pi(M)=N}} y_{\pi(0)}
 \left(\prod_{h=0}^{(9-k)/2}
 B_{\pi(w_{k+1+2h}),\pi(w_{k+2+2h})}\right)\\[-2pt]
 &\hspace{24mm}\cdot
 v_{\pi(w_1)}\otimes\cdots\otimes v_{\pi(w_k)}.
\end{split}
\end{equation}
Here $S_6$ acts on $\mathcal I$. A subset $M$ is called an input
mark: it restricts the label assignments to those carrying $M$ to
the chosen output $N$. For $b=0$ there is just the empty subset and
the sum is unrestricted. All assignments are counted with their
full multiplicities.

The factor $y_{\pi(0)}$ supplies the second occurrence of the label
appearing only once in the word. Each tensor therefore has joint degree
two in $(v_i,y_i)$ for every $i$. Pairing two tensors gives joint degree
four in each label, matching the target quadratic form.

Marks organize the tensors into families indexed by output subsets $N$.
Relabelling permutes these subsets, so summing the quadratic form over all
$N$ restores invariance while retaining information that would be lost by
fully averaging each tensor.

Orthogonal projection removes the trace components. The resulting squared
norms remain nonnegative, while their expansions introduce subtractions of
contracted pairings that help match the target polynomial.

For example, with $k=1$, $b=0$, and
$w=(0,1,1,2,2,3,3,4,4,5,5)$, the tensor is the vector
\[
                 5!\sum_{i=0}^5 y_i v_i\prod_{j\ne i}B_{jj}.
\]
The factor $5!$ counts the assignments of the other labels.

Each block in the file has fields \texttt{r}, \texttt{b},
\texttt{c}, \texttt{rows}, and \texttt{gram}. The field
\texttt{r} is the number $k$ of free slots, not the distinguished
matrix index used earlier. List the $b$-subsets of $\mathcal I$ in
lexicographic order, and put $m_b=\binom6b$. An entry written as
\texttt{[index, coefficient]} in a row means \texttt{coefficient} times
the tensor whose word index and mark index are the quotient and remainder
of \texttt{index} upon division by $m_b$.
File indices start at zero. Summing a row produces a tensor
$X_i(N)$. The same word indices, input marks and coefficients are used
for every output subset $N$ of size $b$.

For example, the first row of the block $(k,b,c)=(3,0,3)$ is
\texttt{[[0,1],[5,1],[10,1]]}. It sums three unmarked tensors with
coefficient one. Their free-slot lists are $(0,1,1)$, $(1,0,1)$ and
$(1,1,0)$; all share scalar pairs $(2,2),(3,3),(4,4),(5,5)$.
Their sum is symmetric in the three slots, illustrating why this row
satisfies $J_3X_0(\varnothing)=3X_0(\varnothing)$.

The field \texttt{gram} is a single flat list formed by
concatenating the lower-triangular rows of a symmetric integer matrix
$G$, including the diagonal. With zero-based indices, its order is
\[
             [G_{00},G_{10},G_{11},G_{20},G_{21},G_{22},\ldots].
\]
The upper triangle is recovered by symmetry.
Table~\ref{tab:blocks} specifies all blocks.

\begin{table}[!ht]
\centering
\begin{tabular}{rrrr@{\qquad}rrrr}
\toprule
$b$&$k$&$c$&size of $G$&$b$&$k$&$c$&size of $G$\\
\midrule
0&1&0&19 &1&3&0&60\\
0&3&3&26 &1&3&$-3$&15\\
0&3&0&25 &1&5&5&57\\
0&5&10&17&2&1&0&24\\
0&5&5&25 &2&3&3&41\\
0&5&2&24 &2&3&0&56\\
1&1&0&26 &2&3&$-3$&13\\
1&3&3&40 & & & & \\
\bottomrule
\end{tabular}
\caption{The fifteen certificate blocks, containing 468 tensor rows in total.
The size of $G$ equals the number of tensor rows in the block.
Every row satisfies $J_kX_i(N)=cX_i(N)$.}
\label{tab:blocks}
\end{table}

Let $\mu$ be the positive integer stored in \texttt{multiplier}.
The multiplier $\mu$ has 116 decimal digits, and the entries of the Gram
matrices have at most 121 decimal digits in absolute value.
The field \texttt{K} is the pair $[197,100]$.

\subsection{An exact verification of the identity}

\begin{proposition}[Exact certificate]\label{prop:certificate}
For the data in \textup{\texttt{certificate.json}}, every Gram block $G$ is
positive definite, every tensor row satisfies $J_kX_i(N)=cX_i(N)$,
and
\begin{equation}\label{eq:certificate}
 720\mu\,y^T(197\,\per(B)C-100DBD)y
  =\sum_{\mathrm{blocks}}\ \sum_{\substack{N\subseteq\mathcal I\\|N|=b}}
             \sum_{i,j}G_{ij}\,\beta_{k,c}(X_i(N),X_j(N))
\end{equation}
for every choice of $v_0,\ldots,v_5\in\R^6$ and $y\in\R^6$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
The program \texttt{verify.py} checks the following finite statements
using only integers and rational numbers. Its inputs are the words,
rows, Gram entries and multiplier defined above.

\paragraph{Positive definiteness.}
We compute the leading principal minors using fraction-free
elimination \cite{Bareiss}. For each symmetric block $G$, start with
divisor $\Delta_{-1}=1$. If $\Delta_i$ is the current diagonal entry
at step $i$, update the trailing entries by
\[
 a_{jk}\longleftarrow
 \frac{\Delta_i a_{jk}-a_{ji}a_{ki}}{\Delta_{i-1}}
                         \quad(j\ge k>i).
\]
The bordered determinant identity identifies $\Delta_i$ with the
determinant of the leading $(i+1)\times(i+1)$ submatrix of the original
$G$. Every division is exact and all 468 determinants are positive.
Sylvester's criterion proves $G\succ0$ for all fifteen blocks.

\paragraph{Tensor identities.}
The coefficient of every formal word in $(J_k-cI)X_i(N)$ is zero,
after the identifications obtained by interchanging scalar-pair
endpoints, reordering scalar pairs and relabelling the six vectors.
These operations are changes of summation variable in
\eqref{eq:word}; the free slots retain their order. The same formal
calculation verifies, for every five-slot row and every contracted
pair $a$, that
\[
                       \Pi_{-3}\tau_aX_i(N)=0.
\]
Consequently the alternating terms in \eqref{eq:beta5} contribute
zero. The remaining rational coefficients in the pairing expansion
have common denominator $302400$. The details of the coefficient
representation are given in Appendix~\ref{app:reproduction}.

\paragraph{Polynomial identity.}
Equations \eqref{eq:beta3} and \eqref{eq:beta5} reduce the right side
of \eqref{eq:certificate} to ordinary tensor inner products. For
words $w,w'$ with $k$ free slots, write $B_w$ for the product of the
Gram entries at the scalar pairs of $w$, and write $\sigma w'$ for
the word obtained by applying $\sigma$ to every label. Summing over
output marks pairs two assignments $(\pi,\pi')$ precisely when
$\pi(M)=\pi'(M')$. With $\sigma=\pi^{-1}\pi'$, this gives the rule
\begin{equation}\label{eq:pairing-rule}
\begin{split}
 &\sum_{\substack{N\subseteq\mathcal I\\|N|=b}}
          \ip{U_{w,M}(N)}{U_{w',M'}(N)}\\
 &\qquad=\sum_{\rho\in S_6}\rho\cdot
   \left[\sum_{\substack{\sigma\in S_6\\\sigma(M')=M}}
    y_0y_{\sigma(0)}B_wB_{\sigma w'}
                  \prod_{s=1}^k B_{w_s,\sigma(w'_s)}\right].
\end{split}
\end{equation}
Here $\rho$ relabels the indices of $B$ and $y$ in each monomial.
For every allowed relative permutation $\sigma$, there are exactly
$6!=720$ common relabellings. This accounts for the normalization
in \eqref{eq:certificate}, including assignments with repeated labels.

Treat the 21 symmetric entries $B_{ij}$ and the six numbers $y_i$
as independent variables. The left side of \eqref{eq:certificate}
is constructed from the permutation definitions of $\per(B)$ and $C$.
The right side is expanded by the preceding pairing rule and the
projection formulas. After multiplying by $302400$, the two integer
polynomials agree on the union of their supports: exactly 390,336
labelled monomials, each with a nonzero coefficient. This is an exact
coefficient comparison, and therefore proves the identity for all
real Gram inputs. Appendix~\ref{app:reproduction} gives the programs
and the remaining implementation details.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
For each block, let $G=Q^TQ$ be a real square-root factorization,
which exists because the checked matrix $G$ is positive definite.
Its contribution for a fixed $N$ to the right side of
\eqref{eq:certificate} equals
\[
               \sum_a\norm*{\sum_iQ_{ai}H_kX_i(N)}^2\ge0.
\]
The eigenvalue checks justify the use of the projection formulas on
these rows. Since $720\mu>0$ and $y$ is arbitrary,
\eqref{eq:certificate} proves \eqref{eq:comparison}. Every real
positive semidefinite matrix of order six has a Gram representation
in $\R^6$, including a singular one. All contractions above still
take place in that fixed space, so there is no change of dimension
or limiting argument at a singular input.
\end{proof}

\section{The complex inequality through order three}
\label{sec:complex}

\begin{proposition}\label{prop:complex}
For every Hermitian positive semidefinite matrix of order at most three,
\[
             q^2\le xW,\qquad
             \per(A)^2-x^2-q^2\ge W^2+xW=\per(A)W\ge0.
\]
Equality in \eqref{eq:main} holds exactly when some diagonal entry is
zero or every off-diagonal entry in the distinguished row is zero.
\end{proposition}
\begin{proof}
A zero diagonal entry gives $\per(A)=x=q=W=0$, as in
Section~\ref{sec:reduction}. Otherwise scale the diagonal to one and
put the distinguished index last. Indeed, under $A\mapsto EAE^*$,
where $E=\diag(d_1,\ldots,d_n)$ is invertible, each of $\per(A),x,q,W$
is multiplied by $\prod_i|d_i|^2$; in $q$, the missing factors of
each double deletion are supplied by $|a_{rj}|^2$.

At order one $q=W=0$. At order two $x=1$ and
$W=q=|a_{12}|^2\le1$, so $q^2\le xW$. At order three put
\[
 s=|a_{12}|,\qquad t=|a_{13}|^2+|a_{23}|^2,\qquad
 u=\operatorname{Re}(a_{12}a_{23}\overline{a_{13}}).
\]
Then $x=1+s^2$, $q=t$ and $W=t+2u$. Positive semidefiniteness gives
$0\le s\le1$ and $\det A=1-s^2-t+2u\ge0$.
It also gives $t\le1+s$: if $z=(a_{13},a_{23})^T$ and $B$ is the
leading $2\times2$ block, the normalized last diagonal entry gives
$zz^*\preceq B$. The largest eigenvalues of these two matrices are
$t$ and $1+s$, respectively. Since
$u\ge-s|a_{13}||a_{23}|\ge-st/2$,
\[
                    W\ge(1-s)t,\qquad W\ge2t-1+s^2.
\]
For $0\le t\le1-s$, the first bound yields
$xW-t^2\ge s^2(1-s)t\ge0$.
For $1-s\le t\le1+s$, the second bound gives
$xW-t^2\ge\varphi_s(t)$, where
\[
                 \varphi_s(t)=(1+s^2)(2t-1+s^2)-t^2.
\]
This function is concave, and
$\varphi_s(1\mp s)=s^2(1\mp s)^2\ge0$, so it is nonnegative
throughout that interval. This proves $q^2\le xW$.
The gap estimate follows from $\per(A)=x+W$ and the gap identity.

If the diagonal is positive, then $\per(A)>0$ by Lemma~\ref{lem:gram}.
Equality in \eqref{eq:main} forces $W=0$, hence $q=0$.
The permanents in $q$ are positive, so every off-diagonal entry in
the distinguished row vanishes. Conversely, this vanishing gives
$W=q=0$ and $\per(A)=x$, hence equality.
\end{proof}

\section{Exact counterexamples at the two endpoints}
\label{sec:endpoints}

We reproduce the two counterexamples and verify their positive
semidefiniteness and strict violation of \eqref{eq:main} using exact
arithmetic.

\subsection{Hutchinson's complex matrix of order four}

Hutchinson's matrix \cite[p.~302]{Hutchinson}, with every printed
decimal read exactly, is $A=10^{-4}M_{\mathrm H}$, where
\[
M_{\mathrm H}=\begin{pmatrix}
10000&-110+2225i&2281-237i&-1790-1755i\\
-110-2225i&10000&9140+1634i&8974+541i\\
2281+237i&9140-1634i&10000&8758-2433i\\
-1790+1755i&8974-541i&8758+2433i&10000
\end{pmatrix}.
\]
It is Hermitian. Its successive leading principal determinants are
\[
 1,\quad\frac{3801491}{4000000},\quad
 \frac{247955783}{50000000000},\quad
 \frac{158072251797}{2000000000000000}.
\]
They are positive, so $A\succ0$ by Sylvester's criterion. At $r=1$,
direct exact evaluation gives
\begin{align*}
 \per(A)&=\frac{10006709159961137}{2000000000000000},\\[4pt]
 x&=\frac{124901223017}{25000000000},\\[4pt]
 q&=\frac{605490242766467}{2000000000000000},\\[4pt]
 \per(A)^2-x^2-q^2&=-\frac{1860237333661068650893733233}{10^{29}}<0.
\end{align*}

Thus $\per(A)^2\approx25.0336$, whereas $x^2+q^2\approx25.0522$.

\begin{remark}[A small exact complex example]\label{rem:complex-example}
Let $\omega$ be a primitive cube root of unity, and let $A$ be the Gram
matrix of $(3,\omega^j)$ for $j=0,1,2$ and $(0,1)$, with the last
vector distinguished. Since
$\prod_{j=0}^2(3X+\omega^jY)=27X^3+Y^3$, Lemma~\ref{lem:gram} gives
\begin{align*}
 x&=\norm{27X^3+Y^3}^2=729\cdot6+6=4380,\\
 \per(A)&=\norm{27X^3Y+Y^4}^2=729\cdot6+24=4398,\\
 q&=3\norm{9X^2-3XY+Y^2}^2=3(162+9+2)=519.
\end{align*}
For $q$, each of the three products with one of the first vectors
deleted has coefficients of absolute values $9,3,1$.
Consequently $\per(A)^2-x^2-q^2=-111357<0$.

More generally, take $(1,\varepsilon\omega^j)$ for $j=0,1,2$ and
the distinguished vector $(0,1)$, where $\varepsilon>0$. The same
polynomial calculation gives
\[
 x=6+6\varepsilon^6,\qquad W=18\varepsilon^6,\qquad
 q=3\varepsilon^2(2+\varepsilon^2+2\varepsilon^4).
\]
Hence
\[
 \frac{q^2}{xW}
 =\frac{(2+\varepsilon^2+2\varepsilon^4)^2}
        {12\varepsilon^2(1+\varepsilon^6)}
 \sim\frac1{3\varepsilon^2}\longrightarrow\infty
          \quad(\varepsilon\longrightarrow0).
\]
No finite universal constant $K$ satisfies $q^2\le KxW$ at complex
order four.
\end{remark}

\subsection{Chalmers's real matrix of order eight}

Use the eight vectors from \cite[Theorem 2.1]{Chalmers}:
\[
 \begin{gathered}
 (1,0,0),\ (0,0,1),\ (1,0,3),\ (-1,0,3),\\
 (1,-4,-2),\ (-1,4,-2),\ (1,4,-2),\ (1,4,2).
 \end{gathered}
\]
Let $Z$ have these vectors as rows and set $A=ZZ^T$. This matrix
is real and positive semidefinite. Moreover,
$Z^TZ=\diag(7,64,35)$, so it has rank three. At the first index,
\[
\begin{aligned}
 (\per(A),x,q)&=(1204741248,1193136480,170552384),\\
 \per(A)^2-x^2-q^2&=-1261300962276352<0.
\end{aligned}
\]
All evaluations in this section can be obtained directly from
permutation sums. The supplement also implements an independent
evaluation of the permanents by the following recurrence. For an
ordered row list $r_1,\ldots,r_m$ and a fixed column set of size
$m$, set $f_0(\varnothing)=1$ and, for $|S|=k$, set
\[
                f_k(S)=\sum_{j\in S}a_{r_kj}f_{k-1}(S\setminus\{j\}).
\]
Grouping bijections by the image of the last row proves that
$f_m$ on the full column set is the required permanent. Gaussian
integers, represented by pairs of integers, suffice for the complex
matrix before division by its scale.

\begin{proof}[Completion of Theorem~\ref{thm:classification}]
The real positive cases follow from Theorem~\ref{thm:quantitative}
and the complex positive cases from Proposition~\ref{prop:complex}.
The matrices above give strict failure at real order eight and
complex order four. Adjoining an identity block retains positive
semidefiniteness and leaves $\per(A),x,q$ unchanged, by the direct-sum
argument in Section~\ref{sec:reduction}. It therefore gives strict
failure at every larger order over the corresponding field.
\end{proof}

\section{Scope of the result}
\label{sec:scope}

The order classification concerns \eqref{eq:main} for every matrix
and every distinguished index. The factor $197/100$ is a certified
upper bound sufficient to settle the real classification; no
optimality is asserted. The smallest constant in
$q^2\le Kx(\per(A)-x)$ on real matrices of order seven and the smallest
constant in $DBD\preceq K\per(B)C$ on real matrices of order six are
different optimization questions. The compression argument supplies
an implication between them, not an equivalence.

\begin{remark}[An exact lower bound for the real constant]\label{rem:cone}
Let $K_7$ be the least constant for which $q^2\le K_7xW$ holds
for every real positive semidefinite matrix of order seven and every
distinguished index. For $\theta>0$, take the six vectors
\[
 v_j=(1,\sqrt\theta\cos(\pi j/3),\sqrt\theta\sin(\pi j/3)),
                       \qquad j=0,\ldots,5,
\]
together with the distinguished vector $(1,0,0)$, and let $A_\theta$ be
their Gram matrix. At $\theta=59/5$, the entries of $10A_\theta$ in the
leading $6\times6$ block are $10+59c_{i-j}$, where
$(c_0,\ldots,c_5)=(2,1,-1,-2,-1,1)$ and subscripts are taken
modulo six; every entry in the last row and column is $10$.
Exact permanent evaluation gives
\[
\begin{aligned}
 10^7x&=676299661201440,\\
 10^7W&=16950333456000,\\
 10^7q&=144888585724800.
\end{aligned}
\]
Therefore
\[
 \frac{q^2}{xW}
 =\frac{101237954636056704964}{55283105582292793149}
 \approx1.83126388,
\]
and Theorem~\ref{thm:quantitative} yields
\[
                          1.8312<K_7\le1.97.
\]
\end{remark}

\appendix
\section{Certificate reproduction and independent checks}
\label{app:reproduction}

The supplement, \texttt{drury-quadratic-supplement-v1.zip}, is archived
together with this paper on Zenodo at
\href{https://doi.org/\supplementdoi}{\texttt{https://doi.org/\supplementdoi}}.
It contains the integer data, five Python programs, instructions and
a file manifest. The file \texttt{certificate.json} has 1,633,664
bytes and SHA-256
\begin{center}\small\ttfamily
c756de7aac625a15c78a0479a823d3fef2\allowbreak
e6da50138a0981c8cb6e3f295d24f7.
\end{center}

With Python 3.10 or later and assertions enabled, run the following
commands from the extracted folder:
\begin{verbatim}
python -B verify.py
python -B coordinates.py
python -B operators.py
python -B endpoints.py
python -B endpoints_independent.py
\end{verbatim}
Do not use Python's \texttt{-O} or \texttt{-OO} flags. All programs
use the standard library, read only the supplied inputs and write
their results to standard output. The verification uses one process
at a time. On the preparation workstation, the coefficient verifier took
about 34 seconds and used about 308 MiB
of peak resident memory; all five programs took about
56 seconds in total. These measurements depend on
the interpreter and machine. The exact coefficient checks performed by
\texttt{verify.py}, together with their justification in
Section~\ref{sec:certificate}, establish the polynomial identity for all inputs.

The separate program \texttt{coordinates.py} shares only the
certificate data. It explicitly evaluates the marked tensors and
all label assignments on examples of ranks three and six, whose
values of $y^T(197\,\per(B)C-100DBD)y$ are 27213648 and 20246283.
It obtains the projection by applying factors $\lambda I-T_k$: the factors
are $\lambda=5+c$ in three slots and $\lambda=2+c,5+c,8+c,10+c$ in five slots.
After division by their product, the change from the original tensor
is in $\ran T_k$, and the program checks every pair trace of the
result to be zero. These two properties identify the orthogonal
projection on the tested tensors without using \eqref{eq:inverse}.
It also checks four extensions at each rank from zero through six
using the permanent recurrence above. These finite examples are
cross-checks; they are not the source of the universal assertion.

The program \texttt{operators.py} imports neither tensor verifier.
On the coordinate bases in dimension six it checks all 78,408
instances of \eqref{eq:contraction}, 7,992 commutation identities,
the three-slot quadratic and spectral identities on 216 basis
vectors, and \eqref{eq:inverse} on 648 basis/eigenvalue cases.
It independently checks the common relabelling multiplicity and
the identity \eqref{eq:kernel} used in Appendix~\ref{app:kernel}.
The two endpoint programs
independently evaluate the permanents by permutation sums and by
subset recurrence, respectively. They also verify $\per(A)\ge q$ at
all twelve distinguished indices of the counterexamples of Hutchinson
and Chalmers.
The independent endpoint program additionally checks the exact values in
Remarks~\ref{rem:complex-example} and~\ref{rem:cone}.

\subsection*{Details of the finite coefficient check}
When a slot exchange or contraction creates a new word, scalar pairs
are sorted and their endpoints may be interchanged. A permutation
fixing label $0$ returns it to a listed representative; the same
permutation is applied to its input mark. Marks related by a
relabelling preserving that word define the same tensor by
\eqref{eq:word}. These identifications are used to collect coefficients
in the slot-eigenvalue and alternating-contraction checks.

In the five-slot pairing formula, the three-slot inner product has
base weight $1/(5+c)$ and correction weights
\[
        \frac1{2+c}-\frac1{5+c},\qquad
        \frac1{8+c}-\frac1{5+c}.
\]
The program represents each symmetric or alternating projection by
a sum of six slot permutations. Pairing two such sums therefore
requires dividing the correction weight by $36$. Double contractions
use the commutation of $T_3$ with the projections; alternating tensors
have zero pair traces. The explicit alternating-contraction check in
Proposition~\ref{prop:certificate} removes the alternating contribution
entirely, and the remaining denominators have least common multiple
$302400$.

For the common relabellings in \eqref{eq:pairing-rule}, let
$\mathcal O$ be an orbit of monomials. The coefficient at each orbit
member after restoring all relabellings is the sum of the partially
computed coefficients over $\mathcal O$, multiplied by
$720/|\mathcal O|$. This orbit--stabilizer count includes nontrivial
stabilizers. An ordinary inner product is also unchanged by applying
the same permutation to both free-slot lists. The program uses each
resulting unordered word pair once, with factor two for distinct
words and the full ordered mark sum for equal words.

\section{Kernel of the cofactor comparison}
\label{app:kernel}

For completeness, the same certificate determines the nullspace
of the comparison matrix; here $\ker\Phi=\{y:\Phi y=0\}$.
\begin{proposition}
For $\Phi=197\,\per(B)C-100DBD$ as in Theorem~\ref{thm:comparison},
$\ker\Phi=\ker C$ when $\per(B)>0$. When $\per(B)=0$, one has $\Phi=0$.
\end{proposition}
\begin{proof}
Assume $\per(B)>0$ and $\Phi y=0$. All contributions in
\eqref{eq:certificate} are nonnegative, so each vanishes.
Positive definiteness of the unmarked one-slot block forces all
its rows to vanish. For its first seven rows, indexed from zero,
the data satisfy
\begin{equation}\label{eq:kernel}
 X_0+10X_1+20X_2+15X_3+30X_4+20X_5+24X_6
                   =120\sum_{i=0}^5y_iD_{ii}v_i.
\end{equation}
Here the empty output mark is suppressed. To check this identity,
place label $0$ in the free slot and pair $j$ with $\sigma(j)$
for $j=1,\ldots,5$, for all $\sigma\in S_5$. Up to relabelling
fixing $0$, the seven resulting word types have multiplicities
$1,10,20,15,30,20,24$. Their sum over common relabellings is the
right side of \eqref{eq:kernel}, since each choice of the free label
leaves $5!$ copies of its deletion permanent. The universal verifier
checks these word types, and the independent operator checker
expands both sides and compares all 438 formal coefficients.

Thus $\sum_i y_iD_{ii}v_i=0$, which gives $y^TDBDy=0$.
Since $y^T\Phi y=0$ and $\per(B)>0$, it follows that $y^TCy=0$ and hence
$Cy=0$, using $C\succeq0$. Conversely, if $Cy=0$, the comparison
$0\preceq100DBD\preceq197\,\per(B)C$ implies $y^TDBDy=0$ and
$DBDy=0$, so $\Phi y=0$. If $\per(B)=0$, the same comparison forces
$DBD=0$ and therefore $\Phi=0$; no kernel formula involving $C$
is asserted in that case.
\end{proof}

\section*{Acknowledgments}
The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic models (Opus and Fable) under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.

\end{document}